\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{An affine plane criterion for derived projection compatibility}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={An Affine Plane Criterion for Derived Projection Compatibility},
  pdfkeywords={projection compatibility, homotopy colimits, affine plane, two-stage algebras, cotangent complex}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\theoremstyle{plain}
\newtheorem*{mainA}{Theorem A}
\newtheorem*{mainB}{Theorem B}
\newtheorem*{mainC}{Theorem C}
\newtheorem*{mainD}{Theorem D}
\newcommand{\A}{\mathbb A}

\newcommand{\LL}{\mathbb L}
\newcommand{\HH}{\widetilde H}
\newcommand{\CD}{C_\Delta}

\newcommand{\ot}{\otimes^{\mathbb L}}

\newcommand{\dd}{\partial}
\newcommand{\eps}{\varepsilon}
\newcommand{\scal}{\mathrm{scal}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\Homk}{\operatorname{Hom}_K}
\DeclareMathOperator{\Map}{Map}

\DeclareMathOperator{\Sym}{Sym}

\DeclareMathOperator{\Spec}{Spec}

\DeclareMathOperator*{\holim}{holim}
\DeclareMathOperator*{\hocolim}{hocolim}
\newcommand{\arxiv}[1]{\mbox{\href{https://arxiv.org/abs/#1}{arXiv:#1}}}
\newcommand{\hexagon}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\setlist{itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\begin{document}
\setlength{\abovedisplayskip}{8pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{8pt plus 2pt minus 2pt}
\title{An Affine Plane Criterion for Derived\\ Projection Compatibility}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
We study the derived fiber obtained by gluing the coordinate
rings of the joint images of polynomial observations. We work
over a field of characteristic zero, with smooth tested images,
exact ordinary recovery and a section of the derived comparison.
Assume that the map to each tested image has surjective
differential at the chosen point. A nontrivial finite positive
minimal model is realizable on the affine plane if and only if
it has at most two stages. The same criterion holds for
realization on some smooth integral affine source with all
tested images of dimension at most two. If $m$ is the highest
generator degree, the plane construction uses polynomials of
degree at most two and tests at most $m+1$ blocks at once,
which is optimal. With one scalar per block the minimum rises
to $m+2$ exactly when some top indecomposable has no cycle
lift. We also give a local reduction on a fixed source and
prove that curve images, even with ramification, force all
triple homotopy Lie brackets to vanish.
\end{abstract}



\section{How much geometry does a differential require?}

Consider the exterior algebra
\[
 D=(\Lambda(a,b,z),\ \dd z=ab),\qquad
 |a|=|b|=1,\quad |z|=3,\quad \dd a=\dd b=0 .
\]
One can obtain this algebra from observations of two ordinary
coordinates $x,y$. Every tested joint image is smooth, every
map to a tested image is a submersion, and the ordinary
compatibility conditions recover the plane exactly.
The product $ab$ appears in the derived fiber. Four blocks
per test suffice. If each block records just one scalar,
five are necessary under the same smoothness and submersion
conditions, even if one increases the dimension of the source.

The same two coordinates suffice for arbitrarily many closed
generators and arbitrarily long products in the differentials of
a second set of generators. We prove the converse as well.
The relevant dimension is the maximum dimension of a tested joint
image. It can be much smaller than the dimension of the source.

\Needspace{10\baselineskip}
\subsection{The realization problem}

Fix a field $K$ of characteristic zero. All DG algebras are
graded commutative, in homological grading with differential
of degree $-1$. We use connective algebras with quasi-isomorphisms
inverted. A derived tensor product is denoted by $\ot$.
Let $X=\Spec B$ be smooth, integral and of finite type over $K$,
and let $o\in X(K)$. A block is a finite list of regular functions
on $X$. We require that all the blocks together generate $B$ as a
$K$-algebra. The same list can occur at several labels.

Let $\Delta$ be a finite simplicial complex containing all
singleton labels, and write $I$ for its nonempty faces ordered
by inclusion. A face $J\in I$ is one test. Put
\[
 P_J=K[\text{functions in the blocks of }J]\subseteq B,
       \qquad X_J=\Spec P_J .
\]
Thus $X_J$ is the scheme-theoretic image of the joint map.
We distinguish three size parameters
\begin{equation}\label{sizes}
  k=\max_{J\in I}|J|,\qquad e=\max_{J\in I}\dim X_J,
        \qquad n=\dim X .
\end{equation}
We call $k$ the test size or arity. For example, a test of the two blocks $(x,y)$ and $x^2$
on the plane has size two and image dimension two,
although it records three functions. The total number of
labels is finite but unrestricted.

In a \emph{smooth split realization}, every $X_J$ is smooth,
and the canonical comparison
\begin{equation}\label{colim}
      \CD=\hocolim_{J\in I}P_J\xrightarrow{\ \eps\ } B
\end{equation}
induces an isomorphism on $H_0$ and comes with a section
$s:B\to\CD$ in derived algebras. The pointed fiber is
\begin{equation}\label{fiber}
                  D=\CD\ot_{B,s}K ,
\end{equation}
augmented by $\eps$ and $o$. It is connected, meaning
$H_0(D)=K$. A test with ring $B$ supplies a section, but
we do not require such a test. A realization is
\emph{submersive at $o$} if $X\to X_J$ has surjective
differential at $o$ for every $J\in I$.
All realizations below are smooth and split, including those
where we drop submersivity.

A \emph{finite positive minimal model} is a free graded
algebra $(\Sym_K V,\dd)$ on a finite-dimensional positively
graded space with $\dd V\subseteq (V)^2$. The differential
of each generator uses generators of strictly smaller degree.
The model has \emph{at most two stages} if one can choose
homogeneous free generators $A\oplus Z$ with
\begin{equation}\label{stages}
         \dd A=0,\qquad \dd Z\subseteq\Sym_K A .
\end{equation}
We allow different word lengths in a single differential.
We consider $D\not\simeq K$ and put $m=\max\{j:V_j\ne0\}$.
Section~\ref{foundations} shows that $m$ is intrinsic and $k\ge m+1$.

\subsection{Main results}

\begin{mainA}[The affine plane criterion]
Let $D\not\simeq K$ have a finite positive minimal model.
The following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The model has at most two stages.
\item There is a realization submersive at $o$ with $e\le2$.
\item There is a realization on $\A^2_K$ with $k=m+1$,
submersive at every point, using only blocks from
\[
              x,\quad y,\quad y+cx,\quad y+cx^2,\quad (x,y)
                         \qquad(c\in K).
\]
\end{enumerate}
In (iii) the tested rings can be taken polynomial, their inclusions
and their maps to $B$ polynomial extensions, and
$\CD\simeq B\otimes_K D$ under and over $B$.
Among submersive realizations the minima of $e$ and $n$ are
both one for zero minimal differential, and both two for
a nonzero two-stage differential.
\end{mainA}

For an augmented algebra $C$ write $Q(C)=K\ot_C\LL_{C/K}$
for its cotangent fiber. The universal derivation gives
\begin{equation}\label{rho}
       \rho_m:H_m(D)\longrightarrow H_m Q(D)=V_m .
\end{equation}
The map sends a cycle to its linear part. In the opening
example $\rho_3=0$. Example~\ref{correction} shows why one
must allow decomposable corrections to top generators.

\begin{mainB}[One scalar per block]
In any submersive realization with $k=m+1$ and
$\dim X_{\{i\}}\le1$ for every label, $\rho_m$ is surjective.
If the model has at most two stages, the minimum test size under
this restriction is
\[
 k_{\scal}(D)=
 \begin{cases}
 m+1&\text{if }\rho_m\text{ is surjective},\\
 m+2&\text{otherwise}.
 \end{cases}
\]
The same minima apply if each block must be a single scalar.
They are attained at the origin of a line or a plane with
polynomials of degree at most two.
\end{mainB}

\begin{mainC}[Reduction on a fixed source]
Given a realization with $m\ge2$, there is one on the same $X$
at the same point with test size $m+1$ and no increase in $e$.
Submersivity at $o$, if present, is preserved. On some Zariski open neighborhood of $o$ the original
and reduced pointed fibers at each $p$ are equivalent as
augmented algebras over the residue field $\kappa(p)$.
\end{mainC}

The construction can replace a whole test by one block and
increase the number of labels. It need not preserve the scalar
restriction. In Example~\ref{jump} no reduction of this size
can preserve all fibers.

\begin{mainD}[Curve images with ramification]
If $e\le1$, every triple bracket in the homotopy Lie algebra
of $D$ vanishes, even without submersivity. A nonzero bracket
is possible on the affine line with smooth tested images.
\end{mainD}

The bracket is the shifted dual of the quadratic differential.
Section~\ref{curves} computes it by a two-variable lifting
problem. The example there shows why submersivity is
needed for the one-dimensional bound and the scalar formula.

\subsection{Context and strategy}

Projection compatibility can be studied by taking the
homotopy colimit of actual joint image rings \cite{Li}.
The cotangent bounds in that work control the linearized
problem. They do not distinguish the opening algebra from
the free algebra on the same three generators with zero
differential. Here that change lowers the minimum source
dimension from two to one. The question therefore requires
control of the nonlinear differential as well.
Two-stage presentations are familiar in rational homotopy theory
\cite{JL}. The relation between the quadratic differential
and the homotopy Lie algebra is classical \cite{FH}.

Tensoring a commutative algebra by a space, as in higher
Hochschild homology \cite{GTZ}, supplies the multiplication in
our construction. We arrange copies of spheres and products of
two spheres so that the extra generators cancel over $K[x,y]$.
The passage to actual joint images controls the test size.
Conversely, at a submersive point the completed image rings
of the same dimension agree along inclusions. For $e\le2$
the remaining diagram is described by a single span. Its
derived pushout accounts for the second stage.
Sections~\ref{plane} and~\ref{lower} prove these two directions.
Section~\ref{scalar} identifies the top cotangent group from
the rank-one faces. Section~\ref{fixed} instead removes
redundant terms of the cotangent complex. The two constructions
answer different questions because the latter can enlarge a
block.

\section{Three calculations for joint images}\label{foundations}

We use the characteristic-zero model of connective commutative
algebras by nonnegatively graded commutative DG algebras
\cite{MM}. Semifree extensions compute cell attachments.
Strict diagrams localized at objectwise weak equivalences
present the corresponding coherent diagrams
\cite[proof of Corollary~1.5.2]{Hinich}. All colimits of
algebras below are derived unless called ordinary. We use
$\otimes_K$ for tensor products over the field, which already
compute derived coproducts. The nerve of a finite poset $P$
has realization $|P|$, its order complex. A flag is a
nonempty strict chain in such a poset.

\subsection{Cotangent fibers and flags}

Every connected augmented algebra has a positive minimal model,
possibly infinite. For clarity, start with $K$ and construct a
map to a representative of the algebra in increasing degrees.
At degree $i$ first kill a basis of the kernel on $H_{i-1}$ by
adjoining generators with the indicated differentials, choosing
bounding chains for their images. Then add closed generators
to cover a complementary subspace on $H_i$. The new
kernel on $H_i$ has decomposable representatives. Indeed, the
coefficients of the first new generators in a cycle vanish by
independence of the classes killed, and the coefficients of the
second vanish in a kernel class by the choice of complement.
There is no kernel to kill at $i=1$. This proves the assertion
by induction and passage to the union.

For this cofibrant model the cotangent fiber is the generator
space with the linear differential, hence just $V$ with zero
differential. In particular a map between connected augmented
algebras inducing a quasi-isomorphism on cotangent fibers is an
equivalence. Represent it between minimal models. Its linear
part is invertible, and the nonlinear terms can be inverted
successively by increasing degree.

\begin{proposition}\label{flags}
Put $E_J=T^*_{o_J}X_J$ and $E_X=T_o^*X$. There is an equivalence
\begin{equation}\label{flag}
 E_X\oplus Q(D)\simeq F_\bullet,\qquad
 F_j=\bigoplus_{J_0<\cdots<J_j\text{ in }I} E_{J_0}.
\end{equation}
The differential deletes an entry with alternating signs and
uses the structure map on the coefficient for deletion of $J_0$.
Consequently $D$ has a finite positive minimal model and
$k\ge m+1$ if $D\not\simeq K$.
\end{proposition}
\begin{proof}
Derived pointed maps into $K\oplus M$ with square-zero ideal $M$
represent derivations. Applying this functor to \eqref{colim}
gives a homotopy limit, so the absolute cotangent fiber is the
homotopy colimit of the $E_J$, concentrated individually in
degree zero by smoothness. The normalized simplicial replacement
is \eqref{flag} \cite{Dugger,Li}. For example, a summand for
$J<J'$ has boundary $v\mapsto\iota_{JJ'}v-v$, where the
two terms belong to $E_{J'}$ and $E_J$, respectively. In the transitivity triangle
for $K\to B\xrightarrow{s}\CD$ the first map on cotangent
fibers splits by $\eps$. The relative term identifies with
$Q(D)$ by base change \cite[Section~7.3]{HA}.
A flag has at most $k$ entries. Thus $F_\bullet$ is finite
and zero in degrees $\ge k$. Applying the minimal model
calculation above gives both conclusions.
\end{proof}

\subsection{Turning a poset into observations}

Let $P$ be a nonempty finite poset carrying finitely generated
subalgebras $R_p\subseteq B$, increasing under inclusion and
together generating $B$. Observe one generating list for each
$p$ (use the constant zero for $K$) and test the chains of $P$.
A chain has actual image ring $R_{\max}$.
The functor sending a nonempty chain to its largest element
is final, in the sense that the comma category over each $p$
has contractible nerve. Indeed it consists of chains
$L$ with $\max L\ge p$. The inclusions
\[
      L\ \supseteq\ L_{\ge p}\ \subseteq\
      L_{\ge p}\cup\{p\}\ \supseteq\ \{p\}
\]
contract its nerve. Thus the coherent algebra is
$\hocolim_P R_p$. Its test size is the maximum chain cardinality.
In particular no additional algebraic relations are imposed in
turning this diagram into actual observations.

\subsection{Polynomial rings indexed by a space}

Write $P\odot S$ for the homotopy colimit of the constant
$K$-algebra $P$ over a finite complex $S$. We also use this
notation for the realization of a finite poset. If
$P=K[t_1,\ldots,t_b]=\Sym_K W$, then
\begin{equation}\label{tensor}
       P\odot S\simeq \Sym_K(W\otimes C_*(S;K))
                  \simeq \Sym_K(W\otimes H_*(S;K)).
\end{equation}
Freeness gives the first equivalence and a splitting over $K$
gives the second. This is the free algebra calculation for
higher Hochschild chains \cite{GTZ}. For connected based $S$
and a polynomial inclusion $P\subseteq B$ define
\[
         R(P,S)= B\ot_P(P\odot S).
\]
The basepoint provides the map from $P$, and collapse gives
the augmentation to $B$. This is the algebraic version of
the Loday construction with coefficients at the basepoint
\cite[Section~2]{Loday}. Splitting off the basepoint in
\eqref{tensor} gives the free algebra over $B$ on symbols
$t_i[c]$, linear in $c\in\HH_*(S;K)$, with zero differential.

For a based map $g:S\to S'$ and an inclusion taking $t$ to a
polynomial $f$, denote the image of $t[c]$ by
$[c]_g f$. For a monomial $u_1\cdots u_q$ of the target
coordinates it is
\begin{equation}\label{diag}
 [c]_g(u_1\cdots u_q)=\sum u_1[c_1]\cdots u_q[c_q],
     \qquad \sum c_1\otimes\cdots\otimes c_q
                          =\delta_q(g_*c).
\end{equation}
Here $\delta_q$ is the homology diagonal with the graded
K\"unneth signs. A point class gives the coordinate itself in
$B$. To see the formula before passing to homology, evaluation
of a product uses the same point in all slots, hence the
diagonal to $(S')^q$, followed by the tensor comparison and
multiplication. This proves \eqref{diag} by the free algebra
adjunction. In particular, maps in a span or a graph with no
composable nonidentity arrows can be represented by these
formulas. Each map from a free algebra is determined up to
homotopy by the homology images of its generators. Edgewise
homotopies suffice for these indexing categories, so a functorial
splitting of chain coalgebras is unnecessary.

\begin{lemma}\label{pair}
Suppose an incidence diagram has a free algebra with zero
differential over $B$ at each vertex and at each edge, with one
map from the edge to each endpoint. Its colimit in $B$-algebras
is modeled by the tensor product of the vertex algebras over $B$
with one generator $\widehat w$ of degree $|w|+1$ for every
edge generator $w$, with
\[
            \dd\widehat w=f_1(w)-f_0(w).
\]
This also holds for degree-zero generators.
\end{lemma}
\begin{proof}
For each edge algebra resolve the multiplication from its tensor
square by adjoining the shifted generators with differentials
the differences of the two copies. A change of variables to one
copy and the differences splits off contractible pairs.
For a pair $\dd h=v$, the derivation sending $v$ to $h$ and $h$
to zero has commutator with $\dd$ equal to the word-length
operator. Dividing by positive length contracts the augmentation
ideal of the pair. Push out these resolutions along all endpoint
maps. This imposes the two incidences of each edge by a derived
pushout and gives the formula.
\end{proof}

In a model whose differentials involve only closed variables, we can eliminate an equation $\dd h=v-P$ where
$v$ is closed and $P$ uses other closed variables. In each
remaining differential write $F(v)-F(P)=(v-P)H$ with $H$
closed. Subtracting $hH$ from the corresponding generator
replaces $F(v)$ by $F(P)$. Here the factor $v-P$ is on the left, so the Leibniz
rule gives $\dd(hH)=(v-P)H$ without a further sign.
The pair $(h,v-P)$ now splits off.
This works in either parity and with coefficients in $B$.

\section{A construction over two coordinates}\label{plane}

The construction uses a graph to specify equations and a
simplicial complex to implement the graph. A vertex or edge of
the graph will usually give many observation labels.

\subsection{From an incidence diagram to tests}

\begin{lemma}\label{incidence}
Let a finite graph without loop edges carry connected based
finite polyhedra $S_v,S_e$, with based maps $S_e\to S_v$ at
incidences. Assign polynomial subalgebras $P_e\subseteq P_v
\subseteq B$ at each incidence, where $B$ is polynomial.
If $M\ge2$, $\dim S_v\le M$ and $\dim S_e\le M-1$, the
colimit of the diagram of $R(P_e,S_e)\to R(P_v,S_v)$
in $B$-algebras is realizable under and over $B$ by actual
observations of test size at most $M+1$. Only the assigned
rings and $B$ are used. If all incidence inclusions and maps
to $B$ are polynomial extensions, so are all tested inclusions
and maps to $B$.
\end{lemma}
\begin{proof}
Triangulate and approximate the two maps from each edge
simultaneously by based simplicial maps, subdividing its domain
as needed \cite[Section~2.C]{Hatcher}. To ensure that only the
basepoint maps to a basepoint, attach an interval at the base
vertex of each space, extend the maps by the identity on the
intervals and use their free endpoints as new basepoints.
Collapse of the intervals is a based equivalence of diagrams.
The dimension hypotheses are unchanged.

Take the nonempty simplices of each piece in reverse inclusion
order. Form a poset $L$ by adding comparisons
\[
      (e,\sigma)\le(v,\tau)
              \quad\Longleftrightarrow\quad
                 \tau\subseteq g_{ev}(\sigma)
\]
at each incidence. Use the constant ring $P_a$ on the piece
$a$, giving a diagram $F$. A chain can change piece only once.
The integers $\dim\sigma+2$ in edge pieces and $\dim\sigma+1$
in vertex pieces strictly decrease along strict comparisons.
Thus there are at most $M+1$ entries.
Left Kan extension to the incidence category gives
$P_a\odot S_a$. Indeed, in the comma category at $v$, sending
an incoming simplex to its image is left adjoint to inclusion
of the vertex piece. The induced maps are those of the given
spaces up to based homotopy. In fact the map on
barycentric subdivisions and the given simplicial map
both take each original simplex into its image simplex.
Straight-line interpolation there fixes the basepoint.
Since nonidentity incidence arrows do not compose, these
homotopies give a comparison of diagrams.

Let $L_0$ consist of the base vertices of the pieces.
It is the incidence category. The desired algebra is
\begin{equation}\label{pushgraph}
      \left(\hocolim_L F\right)
            \ot_{\hocolim_{L_0}F} B .
\end{equation}
Indeed, for a $B$-algebra $T$, maps from \eqref{pushgraph}
to $T$ under $B$ form the homotopy fiber of
\[
   \holim_a\Map(P_a\odot S_a,T)\longrightarrow
   \holim_a\Map(P_a,T)
\]
over the compatible family $P_a\to B\to T$. The limits are
over the opposite incidence category. Homotopy fibers commute
with homotopy limits, and the individual fibers are
$\Map_{B/}(R(P_a,S_a),T)$. This proves the formula.
In particular, a cycle of the incidence graph introduces
no extra copies of a coordinate from $B$.

Adjoin a new object $*$ above $L_0$ with ring $B$.
Among the strict predecessors of $*$ the subposet $L_0$ is
final. Each such simplex contains its own base vertex by the
inverse-image property, and this vertex is initial among
base vertices above it. Attaching $*$ therefore computes
\eqref{pushgraph}. Delete $L_0$. The remaining poset is final,
since the only remaining object above a deleted base vertex
is $*$. In a chain ending at $*$ with a predecessor, replace
$*$ by the base vertex of the last preceding piece to see
that the length bound still holds. Use one block per remaining
object and test chains as in Section~\ref{foundations}.
The block at $*$ supplies the section and generates $B$.
The spaces are connected, so their reduced homology is in
positive degrees. Thus $H_0=B$ by Lemma~\ref{pair}.
\end{proof}

\subsection{One differential at a time}

Set $B=K[x,y]$. Use a central vertex with ring $K[x]$ on a
connected based complex $W$. Write $X[c]=x[c]$ there.
For the next construction fix $p\ge1$ and choose $\ell\ge1$ spaces $S_j$,
each either $S^p$ or $S^{a_j}\times S^{b_j}$ with
$a_j,b_j\ge1$, $a_j+b_j=p$, and choose based maps $g_j:S_j\to W$.
Let $c_j$ be the oriented top class. For polynomials
$f_j$ equal to a multiple of $x$ or $x^2$, put
$\Psi_j=[c_j]_{g_j}f_j$ as in \eqref{diag}.

\begin{lemma}\label{sum}
If $\dim W\le M$ and $1\le p\le M-1$, one can extend the
incidence diagram so that, relative to the central vertex,
the only new generator after cancellation is $z$ with
\[
             |z|=p+1,\qquad \dd z=\sum_{j=1}^{\ell}\Psi_j .
\]
\end{lemma}
\begin{proof}
For each $j$ add a vertex with ring $B$ on $S_j$.
Attach three edges there, each with space $S_j$ mapping by
the identity to this vertex. The ring of each edge is also
the ring of its opposite endpoint, as specified below.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Ring & Opposite space & Map to that space\\
\midrule
$K[x]$ & $W$ & $g_j$\\
$K[y]$ & one common $U_0$ & $u_j$\\
$K[y+f_j(x)]$ & a separate $U_j$ & second projection or collapse\\
\bottomrule
\end{tabular}
\end{center}
For products $U_j$ is the second sphere, and otherwise it
is a point. Take $U_0$ to be the wedge of the first spheres
from all products and $\ell-1$ copies of $S^p$ with classes
$e_1,\ldots,e_{\ell-1}$. On lower classes $u_j$ is the first
projection into its own summand. On top classes prescribe
\[
         c_j\longmapsto e_j\quad(j<\ell),\qquad
         c_\ell\longmapsto-\sum_{j<\ell} e_j .
\]
For spheres use pinch maps and degrees. For a product, pinch
a ball inside the top cell to obtain a map to $S_j\vee S^p$
that is the identity on lower homology and sends the top
class to the sum of the two top classes. Follow by the first
projection and the indicated sphere map. This can be made
based by homotopy extension.

Apply Lemma~\ref{pair}. The first two edges eliminate the
positive copies of $x,y$ at the $B$ vertex in favor of
$X[(g_j)_*c]$ and $Y[(u_j)_*c]$, respectively. The third gives,
for each basis class $c$ of positive homology, the equation
\[
              Y[(u_j)_*c]+[c]_{g_j} f_j
                                -T_j[(\mathrm{pr}_2)_*c] ,
\]
where $T_j$ denotes the variables of $U_j$ and the last term
is zero for a sphere. The factor equations of a product
eliminate its first-sphere variable at $U_0$ and its
second-sphere variable at $U_j$ with coefficients $1,-1$.
Neither occurs in a top equation. The remaining differentials are
\[
       Y[e_j]+\Psi_j\quad(j<\ell),\qquad
                          -\sum_{j<\ell}Y[e_j]+\Psi_\ell .
\]
Replace the last shifted generator by the sum of all $\ell$
shifted generators and cancel the first $\ell-1$ pairs.
The argument includes $\ell=1$. Each ring inclusion into $B$
is a polynomial extension since $(x,y+f_j(x))$ is a coordinate
system.
\end{proof}

\subsection{Products and arbitrary word lengths}

For a sphere the choice $f=\lambda x$ contributes
$\lambda X[g_*c]$. For a product with factor classes $u,v$,
orient the top class by $c=u\times v$. Its reduced
diagonal is $u\otimes v+(-1)^{|u||v|}v\otimes u$.
With $f=\lambda x^2/2$, formula \eqref{diag} gives
\begin{equation}\label{cross}
    [c]_g f=\lambda x X[g_*c]+\lambda X[g_*u]X[g_*v].
\end{equation}
The two cross terms have the same sign after reordering because
the diagonal sign $(-1)^{|u||v|}$ is cancelled by the swap
of the graded variables.

\begin{proof}[Proof of Theorem A, construction]
First prescribe closed positive generators $A_i$ and further
generators of degrees at most $M$ with differentials that
are sums of linear and quadratic terms in the $A_i$.
Move closed generators to the first list. Assume all degrees
are at most $M$, with $M\ge2$. Take $W$ to be a wedge of
one sphere of dimension $|A_i|$ per closed generator and
one product $S^{|A_i|}\times S^{|A_k|}$ for each occurrence
of a quadratic term $\lambda A_iA_k$. The central vertex
supplies $A_i$ and, from each product, two factor variables
$U,V$ and a top variable $C$.

Use Lemma~\ref{sum} separately for each nonzero differential.
Each application has its own auxiliary vertices and edges.
Only the central vertex is shared.
For a linear term use its sphere and $\lambda x$. For a
quadratic term use the product with its inclusion into $W$
and $\lambda x^2/2$. By \eqref{cross} this produces
$\lambda x C+\lambda UV$. For that product impose three
additional differentials by the same lemma,
\[
                         U-A_i,\qquad V-A_k,\qquad C.
\]
For the differences use two spheres mapping to the two
specified classes, with $x$ and $-x$. For $C$ use the product
itself with $x$. Cancellation leaves $\lambda A_i A_k$,
removing the whole term $\lambda x C$ over $B$. Repeated even
generators pose no problem since the two factor spheres were
distinct. Odd squares vanish. All spaces used on edges have
dimension at most $M-1$, since each product has the degree
of a differential. The closed degree-$M$ spheres occur only
at a vertex as summands of $W$.

For a minimal model \eqref{stages} with nonzero differential
take $M=m$. Replace each word $A_{i_1}\cdots A_{i_q}$ of
length $q>2$ by $T_{q-1}A_{i_q}$, with $T_1=A_{i_1}$,
new closed generators $T_j$ of the prefix degrees, and
\[
                \dd G_j=T_j-T_{j-1}A_{i_j}\quad(2\le j<q).
\]
Each proper prefix has degree at most $m-2$.
Eliminating these pairs recovers the word in its given order.
The graph construction and Lemma~\ref{incidence} now give
$\CD\simeq B\otimes_K D$ under and over $B$, with $k=m+1$
by Proposition~\ref{flags}.

For zero differential, on the line use the scalar $x$ at
every vertex of a triangulated wedge of spheres, one of
dimension $|A_i|$ per generator. Equation \eqref{tensor}
gives the answer with a section from a vertex, including
$m=1$. To use the plane, attach an edge from one vertex to a
new label $y$. The edge has ring $B$ and the resulting
pushout simply extends scalars from $K[x]$ to $B$.
All asserted submersions follow from the polynomial
extensions. This proves (i) implies (iii), and (iii) implies
(ii) by $e\le n$.
\end{proof}

\begin{example}\label{torusplane}
For the opening example use just $W=S^1\times S^1$, with
variables $a,b,C$ for the two factors and the top class.
Use Lemma~\ref{sum} twice, each time with $\ell=1$ and the
identity map on $W$. The choices $x^2/2$ and $x$ give
\[
             \dd z_0=xC+ab,\qquad \dd h=C .
\]
Then $z=z_0-xh$ has differential $ab$. The pair $(h,C)$
contracts. This calculation works at every value of $x$.
Here $M=3$ and the largest test has four labels.
\end{example}

\section{Recovering two stages from image dimension}\label{lower}

The construction used polynomial rings and coordinate
projections. The converse allows arbitrary smooth tested images.
We work at the specified point throughout this section.

\subsection{What finite test algebras detect}

A test algebra $T$ here is a finite-dimensional connective
augmented DG algebra with nilpotent augmentation ideal $J_T$.
Write $\Map_*$ for the derived space of augmented maps and
$[\,\cdot\,,\,\cdot\,]_*$ for its components.

\begin{lemma}\label{detect}
Let $A$ and $A'$ be finite positive minimal models, the former
of highest generator degree $m$. If $[A,T]_*$ and $[A',T]_*$
are naturally isomorphic on tests with $J_T^{m+1}=0$, then
$A$ and $A'$ are isomorphic as augmented DG algebras.
\end{lemma}
\begin{proof}
Tests $K\oplus W$ with square-zero ideal $W$ in positive degrees
and zero differential identify the two graded generator spaces.
Writing $V,V'$ for the two generator spaces, the functor
$[A,K\oplus W]_*$ identifies with
$\operatorname{Hom}_{\mathrm{gr}}(V,W)$, and similarly for $A'$.
Yoneda therefore identifies the given bijections on these tests
with precomposition by an isomorphism $\phi:V'\to V$.
Now use the test
\begin{equation}\label{short}
              T_A=A/\bigl(A_{>m}+\dd A_{m+1}\bigr).
\end{equation}
The denominator is a differential ideal by positivity.
The quotient is finite, unchanged below $m$, and has the same
indecomposables by minimality. The class of the projection
corresponds to a map from $A'$ to $T_A$, which can be
represented strictly. After composition with the quotient
$T_A\to K\oplus V$, the projection of $A$ has linear part
$\mathrm{id}_V$. Naturality implies that the representative
from $A'$ has linear part $\phi$.
Lift the generator images to $A$ in their degrees. The
differential identities hold since they have degree less than
$m$. The resulting map is invertible by triangularity.
\end{proof}

\begin{lemma}\label{charts}
For a smooth affine algebra $P$ at a rational point, the functor
$\Map_*(P,T)$ on test algebras can be computed in formal
coordinates. Each parameter takes values in the simplicial
vector space
\[
                    Z_0(\Omega_\bullet\otimes J_T)
\]
where $\Omega_q$ is the polynomial de Rham algebra of the
$q$-simplex in nonpositive homological degrees. Pointed maps
of smooth rings act by substitution of their completed series.
The comparison is natural for diagrams, also for $T$ with
nonzero differential.
\end{lemma}
\begin{proof}
Use the simplicial frame given by the connective covers of
$K\oplus(\Omega_q\otimes J_T)$. Indeed the maps from constants
are quasi-isomorphisms by polynomial contraction, and
restriction to a simplex boundary is surjective on forms,
giving the matching fibrations. We recall one proof of
extendability. Treat the faces $t_i=0$ successively, pulling
back the residual form by $t_j\mapsto t_j/(1-t_i)$ for $j\ne i$.
Multiply by $(1-t_i)^N$ with $N$ greater than the pole orders.
This leaves the prescribed value on that face and vanishes
on earlier faces by compatibility, also at the opposite
endpoint in dimension one. This proves extension, including
for a subcomplex by adding simplices. See also
\cite{Getzler,Lunardon} for the simplex forms.

There is a natural map from the strict simplicial mapping
set to the derived one by functorial cofibrant replacement.
It is an equivalence for polynomial $P$. Both mapping problems
are unchanged by localization at functions nonzero at the
point, since their images are units in degree-zero cycles
and in $H_0$, respectively. Locally choose a smooth presentation
with centered variables $(u,v)$ and a regular sequence of
equations $f$ having invertible $v$-Jacobian at the point
\cite{Stacks}. In detail, after localization the presentation has the form
\[
       R/(f_1,\ldots,f_c)\simeq R\ot_{K[z_1,\ldots,z_c]}K,
       \qquad R=K[u,v]_g,\quad z_i\mapsto f_i ,
\]
where the other map sends all $z_i$ to zero. The equivalence
uses regularity of the equations in this presentation.
The three terms of the pushout have the strict mapping
models just described. The strict fiber of $f$ on the tuples
of cycles represents the ordinary quotient, and the homotopy
fiber represents the derived pushout. The formal change $(u,v)\mapsto(u,f)$ is an actual
isomorphism on the simplicial tuples because the ideal is
nilpotent levelwise. In these coordinates the map is a
projection of simplicial vector spaces, so its strict fiber
computes the homotopy fiber. This verifies the natural
comparison locally. Centered strict maps factor through the
completion, which gives the stated simultaneous substitutions.
\end{proof}

\subsection{A diagram with two positive dimensions}

Assume $e\le2$ and submersivity. Call $\dim X_J$ the rank of
$J$. The rank-zero faces have ring $K$ and form a lower set.
They can be removed by left Kan extension from the positive
faces. By Lemma~\ref{charts}, each completed image ring
embeds into $\widehat{\mathcal O}_{X,o}$ as a power series
subring on part of a regular system of parameters. Indeed
the pulled-back parameters have independent linear parts.
Comparable faces of equal rank thus give the very same
subring by the formal inverse function theorem.

Choose parameters once on each connected component of a
fixed rank. All comparisons inside it are identities. Between
a rank-one component and a rank-two component every incidence
uses the same power series, since both subrings have been
fixed inside the source. Replace each component by the
polynomial ring on its parameters and truncate these series
at ordinary degree $m$. A chain has at most one strict increase
of positive rank, so these polynomials give an actual diagram.
On tests with $J_T^{m+1}=0$ it computes the original diagram
of pointed mapping spaces, with all coherences.

Write $L_i,H_j$ for the low and high components, with
polynomial rings $A_i,B_j$, respectively. For each incident
pair let $Z_{ij}$ be the poset of $(l,h)\in L_i\times H_j$
with $l\le h$, ordered coordinatewise. The colimit
of the polynomial diagram is the pushout
\begin{equation}\label{rankspan}
 \left(\bigotimes_i A_i\odot |L_i|\right)
       \ot_{\bigotimes_{ij}(A_i\odot |Z_{ij}|)}
 \left(\bigotimes_j B_j\odot |H_j|\right),
\end{equation}
where tensor products of the displayed families are over $K$.
Indeed left Kan extend the low diagram. At $h$ its value
is the colimit over the low $l\le h$. For the contribution from $L_i$ this is exactly the
left Kan extension of the constant $A_i$ along
$Z_{ij}\to H_j$. Indeed, over $h$ the pairs $(l,h')$ with
$h'\le h$ admit the final subposet of pairs $(l,h)$, by
the retraction $(l,h')\mapsto(l,h)$ left adjoint to inclusion.
Taking the colimit over the high part therefore gives the
middle algebra. Push out to the actual high values, extending
both high diagrams by the initial algebra outside that upper
set. The two arrows in \eqref{rankspan} use the projections
from $Z_{ij}$ and the fixed substitutions.

By \eqref{tensor} the three terms are free on homology
with zero differential, using unreduced homology also on
disconnected incidence spaces. By Lemma~\ref{pair} their
pushout has closed generators of nonnegative degrees and
additional positive generators with differentials in the
closed algebra.

\subsection{Imposing the section}

Choose $n$ centered functions from individual blocks with
independent differentials on $X$ at $o$. They exist since
all the functions together generate $B$. Put $U=K[t_1,\ldots,t_n]$.
The map $U\to\CD$ from these functions is homotopic to the
one through $B$ and the section, since maps from a polynomial
algebra up to homotopy are determined on $H_0$. The same
holds for pointed maps using the centered functions.
By Lemma~\ref{charts}, restriction from $B$ to $U$ is an
equivalence on the pointed mapping spaces into $T$. Hence
$\Map_*(D,T)$ is the homotopy fiber over zero of evaluation
on the chosen functions.

To retain the evaluation map in \eqref{rankspan}, adjoin
a separate object $K[t_r]$ with a generating arrow to the
singleton ring containing the $r$th chosen function.
In the polynomial diagram truncate the series for this
arrow at degree $m$. Define all its outgoing composites
by actual polynomial composition. They agree with the
original series on our tests since $J_T^{m+1}=0$. This
keeps the comparison natural with respect to evaluation,
without requiring truncation to preserve strict composition.
The added objects do not change the colimit, since each maps
first to its specified singleton. Their maps define the
chosen functions in the ordinary variables of the outer
terms. Imposing them by derived base change simply
adds degree-one generators with these functions as differentials.
The resulting finite semifree model has the correct pointed
mapping functor on the indicated tests.

\begin{proof}[Proof of Theorem A, converse and minima]
Write $w_1,\ldots,w_b$ for the centered ordinary variables
of this last model. The tangent space of its ordinary spectrum
at the point vanishes, by comparison on dual numbers with
$H_0(D)=K$. Thus one can choose $b$ degree-one generators
$\eta_i$ with $\dd\eta_i=f_i(w)$ having invertible linear
coefficient matrix. Write $S$ for the subalgebra on $w,\eta$ and
$Z_T=Z_0(\Omega_\bullet\otimes J_T)$. As $S$ models a
\emph{derived} zero locus, the formal inverse
argument of Lemma~\ref{charts} gives
\[
 \Map_*(S,T)\simeq\operatorname{hofib}_0(f:Z_T^b\to Z_T^b)
                           \simeq * .
\]
This is a pointed assertion. The equations need not cut out
just the origin globally. The full algebra is semifree
over $S$, so setting $w,\eta$ to zero computes its derived
pushout along $S\to K$ and preserves the pointed test functor.

All remaining degrees are positive. In the differential of a
remaining shifted generator a nonzero linear term can be made
one closed variable by a change of basis. Its other terms
are decomposable in smaller degrees. The cancellation after
Lemma~\ref{pair} removes this pair, preserving the two-stage
form. Iterating gives a finite positive minimal model with
at most two stages. Lemma~\ref{detect} identifies it with
the given model of $D$.

If $e\le1$ there is no incidence between positive ranks.
Only the section equations occur. Their linear parts are
independent since they pull back to independent cotangent
vectors on $X$. They exhaust the ordinary variables by the
tangent calculation. All surviving generators are closed.
Finally $e=0$ gives only initial rings, and $e\le n$.
The constructions in Section~\ref{plane} prove both minima.
\end{proof}

\Needspace{11\baselineskip}
\begin{example}\label{three}
Take closed $a,b,c$ of degree one, $p,q$ of degree three
and $z$ of degree five, with
\[
              \dd p=ab,\qquad \dd q=ac,\qquad
                                  \dd z=cp+bq .
\]
The two terms in $\dd^2 z$ cancel. No nonzero linear
combination of $p,q$ admits a closed lift, since $ab,ac$
are independent and every decomposable of degree three is
closed. In any generating system the quadratic part on the
top generator remains nonzero, since changing a generator
by decomposables affects its differential only in length at
least three. A two-stage presentation would need degree-three
closed generators to produce this quadratic part. Hence
every submersive realization has $e\ge3$, regardless of
the number of tests.
\end{example}

\section{One scalar per block}\label{scalar}

The lower bound here only requires the individual image
dimensions to be at most one. A joint image may have much
larger dimension.

\subsection{Where can a top cycle be supported?}

\begin{lemma}\label{support}
Suppose $k=m+1$, all singleton ranks are at most one and the
realization is submersive. Every degree-$m$ cycle of
\eqref{flag} is supported on flags of rank-one faces.
\end{lemma}
\begin{proof}
A flag in degree $m$ runs from a singleton to a face $S$ of
size $m+1$, adding one label at a time. Fix $S$ and the first
label $i$. Exchanging two consecutive additions after $i$
negates the coefficient in $E_{\{i\}}$. Indeed the flag with
the intervening face omitted has just these two refinements,
with the same boundary sign and unchanged coefficient space.
Thus a nonzero coefficient occurs for every ordering after $i$
if it occurs for one.

For such a nonzero coefficient, make any other label $j$ the second one. Omitting the first
face gives the relation
\[
            \iota_i v_i+\iota_j v_j=0
                             \quad\text{in }E_{\{i,j\}},
\]
since there are exactly two refinements at the bottom.
Both cotangent maps are injective by submersivity. The two
lines therefore have the same image. This holds for every
$j$, including the case $m=1$ without any exchanges.
The singleton cotangent images span $E_S$ because their rings
generate $P_S$. Hence $S$ and all its nonempty subfaces have
rank one.
\end{proof}

\begin{corollary}\label{topiso}
Under the hypotheses of Lemma~\ref{support}, let $L$ run
through the connected components of the subposet of rank-one
faces. Write $E_L$ for the common cotangent line of a component
inside $E_X$. The component inclusions induce an isomorphism
\begin{equation}\label{topdecomp}
 \bigoplus_L E_L\otimes_K H_m(|L|;K)
                    \xrightarrow{\ \sim\ } H_mQ(D).
\end{equation}
In particular, $\dim V_m=\sum_L\dim H_m(|L|;K)$.
\end{corollary}
\begin{proof}
Each component gives the ordinary flag complex with constant
coefficient $E_L$. These subcomplexes form a direct sum
inside $F_\bullet$. Lemma~\ref{support} places all top cycles
in their sum. Neither complex has chains in degree $m+1$,
so there are no boundaries to quotient out in degree $m$.
Use Proposition~\ref{flags} and $m>0$.
\end{proof}

\begin{proof}[Proof of Theorem B, necessity]
We lift the summands of \eqref{topdecomp} to actual cycles.
Let $C_L=\hocolim_{J\in L} P_J$ and $A_L=K[t]\odot|L|$.
The completed rings in $L$ agree inside the completed source.
Use one common parameter $t$, identifying $E_L$ with $K\,dt$.
By Lemma~\ref{charts} the pointed mapping spaces of $C_L$
and $A_L$ into nilpotent tests are naturally equivalent.
Only this comparison on tests is needed.

Identify $D$ with its minimal model and form $T_D$ as in
\eqref{short}. Postcomposition with $T_D\to K\oplus V$
gives a commutative square
\[
\begin{array}{ccc}
 [C_L,T_D]_*&\xrightarrow{\ \sim\ } &[A_L,T_D]_*\\
 \big\downarrow&&\big\downarrow\\
 {[C_L,K\oplus V]_*}&\xrightarrow{\ \sim\ } &[A_L,K\oplus V]_* .
\end{array}
\]
The bottom comparison uses only the linear term of the
parameter since the ideal is square-zero. In particular it
identifies $Q(C_L)$ with $K\,dt\otimes C_*(|L|;K)$.

Take the upper left class of $C_L\to\CD\to D\to T_D$.
Represent the corresponding upper right class using the
free model \eqref{tensor} with zero differential.
For $c\in H_m(|L|;K)$ the image of $t[c]$ is a cycle in
$T_D$. It lifts to a cycle in $D$ since degree $m-1$ is
unchanged. By the square, the linear part of the lift is
the image of $dt\otimes c$ in \eqref{topdecomp}. These
images span $V_m$, proving surjectivity of $\rho_m$.
\end{proof}

\subsection{Replacing a full observation by two scalars}

Use the poset realization of Section~\ref{plane} with $B=K[x,y]$.
The vertices carrying $B$ form an upper set. Along a chain
all other vertices have a single scalar type, since comparable
rings of dimension one agree in this construction.
Replace each $B$ vertex by two labels carrying $x$ and $h=y+x$,
in layers $0,1$, respectively. For a chain with $B$ part
$b_1<\cdots<b_q$, $q>0$, retain its initial scalar part and
join it to each of the $q$ simplices
\begin{equation}\label{prism}
       (b_1,0),\ldots,(b_j,0),(b_j,1),\ldots,(b_q,1),
                                  \qquad 1\le j\le q .
\end{equation}
Take all faces and leave scalar-only chains unchanged.
On the $B$ part the simplices are exactly the chains in the
product poset $\{b_1<\cdots<b_q\}\times\{0<1\}$, since
\eqref{prism} lists its maximal chains. Thus the construction
restricts to the same subdivision on every subchain. It
increases the test size by at most one.

Forgetting layers sends new faces to old ones. To compute
the left Kan extension over an old face take the colimit
over its entire refinement. When $q>0$ all maximal simplices
there contain the edge $\{(b_1,0),(b_q,1)\}$. Consequently
the faces containing that edge form a final subposet, by
adjoining it to any face. This subposet has a least element
and constant ring $B$. When $q=0$ the old simplex is terminal.
The equivalences to the old rings are induced by inclusions
and hence compatible. We recover the same algebra over $B$,
and take the section from the edge replacing $*$.

For smoothness consider a refined face. With both layers
present its image ring is $B$. Otherwise there is at most
one old scalar type in addition to the one layer. Linear
pairs are either independent or repetitions up to a scalar.
The pair $x,y+cx^2$ is a coordinate system. For the remaining
pair $(h,y+cx^2)$ the Jacobian determinant is $1-2cx$.
Its value at the origin is one. Thus the pair generates a
polynomial subalgebra on two generators and defines a
submersion at zero, though it may be ramified elsewhere. These checks give smooth images and submersivity
at the required point.

\begin{proof}[Proof of Theorem B, attainment]
For a nonzero differential the refinement gives $k\le m+2$.
For zero differential the line construction already gives
$m+1$. If $\rho_m$ is not onto, necessity excludes $m+1$.

If $\rho_m$ is onto, replace the top generators by closed
lifts of a basis. This is an invertible change of generators,
and no other differential uses them by degree. In a two-stage
presentation the remaining lower generators still give a
two-stage model. If it is nonempty, its highest degree is at
most $m-1$, so the construction just given has test size at
most $m+1$. Wedge one triangulated $m$-sphere per removed
generator at a fixed $x$ label, using $x$ at all new vertices.
In the plane use the $x$ endpoint of the edge giving the
section. Gluing at a vertex computes the pushout over $K[x]$,
since every chain of faces is contained in one of the pieces.
By \eqref{tensor} this adds precisely the free closed factors.
If only top generators occur use the line directly.
Proposition~\ref{flags} gives equality.
Every single scalar has image dimension at most one, and
the constructions attaining both bounds already use single
scalars. This proves the assertion for both restrictions.
\end{proof}

\Needspace{7\baselineskip}
\begin{example}\label{correction}
Take $|x|=2$, $|v|=5$, $|z|=7$, with $\dd x=0$,
$\dd v=x^2$ and $\dd z=x^3$. The top generator as displayed
is not closed. Nevertheless $z-xv$ is closed, so the minimum
scalar test size is eight. Omitting $v$ gives a model with the
same largest degree but no decomposable correction of degree
seven. Its scalar minimum is nine.
\end{example}

\section{Reducing test size without changing the source}\label{fixed}

The construction now starts with an arbitrary realization.
Smoothness is retained, while submersivity is optional.

\subsection{Changing a diagram of flags}

Let $\mathcal F$ be the nonempty flags of $I$ ordered by
reverse inclusion. Assign $P_\sigma=P_{J_0}$ to
$\sigma=(J_0<\cdots<J_j)$ and use inclusions on passage to
subflags. The first-object functor $\mathcal F\to I$ is final.
Its comma category over $J$ consists of flags on $I_{\ge J}$
ordered by reverse inclusion. The nerve is a subdivision of a
cone up to order reversal. Thus the full flag diagram has
colimit $\CD$.

For the cotangent calculation on this new poset we use a
cellular description. More generally let each flag $\sigma$
of an order complex carry a vector space $E_\sigma$ in degree
zero, mapping to the spaces of its subflags. The homotopy
colimit is computed by
\[
        \bigoplus_{\dim\sigma=j} E_\sigma
                       \quad\text{in degree }j
\]
with alternating face maps. Indeed filter the simplicial
replacement by the dimension of the largest flag in a chain
of subflags. The new part at $\sigma$ is the cone on the
subdivision of its boundary, relative to that boundary,
with coefficient $E_\sigma$. Its relative homology is
$E_\sigma$ in degree $j$. The induced boundary takes the
oriented sum of the face maps. There is only one row in the
filtration spectral sequence. This calculation and its maps
are natural in inclusions of subcomplexes and maps of
coefficients. For $E_\sigma=E_{J_0}$ it recovers \eqref{flag}.

\begin{proof}[Proof of Theorem C]
In each summand of $F_m$ choose a basis. From their union
select vectors whose classes form a basis modulo
$\im(\dd:F_{m+1}\to F_m)$. With $U_\sigma$ the span of the
chosen vectors in that summand, we have
\begin{equation}\label{basis}
        F_m=U\oplus\dd F_{m+1},\qquad
        U=\bigoplus_{\dim\sigma=m}U_\sigma .
\end{equation}
Delete the flags of dimension greater than $m$. On each
remaining $m$-flag replace $P_{J_0}$ by the polynomial ring
generated by lifts of the chosen vectors to functions in
$P_{J_0}$ vanishing at $o_{J_0}$. For the empty list use $K$.
These lifts are algebraically independent. Their differentials
extend to a parameter system in the smooth completed local
ring at that point. There is no compatibility problem because
the modified flags are minimal in the retained reverse order.
If the images are affine spaces, start with the centered classes
of polynomial coordinates and take the corresponding sublists
of coordinates.

The new cellular complex maps to the original by the identity
below $m$ and inclusion of $U$ at $m$. The boundary image in
degree $m-1$ is unchanged. Moreover $U\cap\ker\dd$ maps
isomorphically onto $H_m(F_\bullet)$ by \eqref{basis}, and
$H_j(F_\bullet)=0$ for $j>m$ by Proposition~\ref{flags}.
Thus we have an isomorphism on all cotangent homology at $o$.

In ordinary algebras the colimit remains $B$. Since $m\ge2$,
all vertices and edges were retained unchanged. An edge
$J_0<J_1$ with ring $P_{J_0}$ enforces precisely the original
compatibility. A map out of any longer flag is forced by its
map to the first vertex, and the edge compatibilities make
all subflag maps consistent. This includes the restrictions
to the selected polynomial subrings.

Use one block per retained flag and test chains as in
Section~\ref{foundations}. The vertex flags include the old
singleton rings, so the full observation still generates $B$.
The size of a chain is at most $m+1$. The image dimensions
do not increase, and injectivity on cotangents into $X$ at
$o$, if given, is preserved by the choice of subspaces.
The inclusions of the new rings in the original flag diagram
induce a comparison $C'\to\CD$ over $B$.

We justify compatibility with sections even if there is no
full test. For a connective algebra $R$ with $H_0 R=B$ smooth,
the identity of $B$ lifts to a section $B\to R$ unique up to
homotopy over $B$. Indeed use the Postnikov tower
\cite[Section~7.4]{HA}. At step $j\ge1$ the obstruction and
the ambiguity on components lie respectively in
\[
     \operatorname{Ext}^{j+1}_B(\LL_{B/K},H_jR),\qquad
     \operatorname{Ext}^{j}_B(\LL_{B/K},H_jR).
\]
Both vanish since $\LL_{B/K}$ is projective in degree zero.
The nonempty lift spaces are translates of derivation spaces
with coefficients $H_jR[j]$, hence $(j-1)$-connected.
Their increasing connectivity gives existence and connectedness
in the inverse limit. Consequently the comparison respects
the sections up to a chosen homotopy. The transitivity split
in Proposition~\ref{flags} gives an isomorphism on the cotangent
homology of the pointed fibers. The minimal model argument of
Section~\ref{foundations} proves their equivalence, and the
lower bound forces $k=m+1$.

Finally, perform the cellular comparison over $B$, using
$B\otimes_P\Omega^1_{P/K}$ for each ring $P$ of the old or new
diagram. These are finite projective modules by smoothness.
Their comparison specializes at every point to the absolute
cotangent comparison there, by the cellular calculation
with the corresponding residue field. Its cone is a bounded
complex of finite projectives and is acyclic after tensoring
with $K$ at $o$. It is acyclic on
some principal open containing $o$. For instance, over the
local ring one successively splits off unit entries of the
differentials until the remaining differentials vanish modulo
the maximal ideal. Acyclicity of the fiber forces the remainder
to be zero. The finitely many splittings persist after inverting
one function nonzero at $o$. Specializing at any point of this
open therefore gives the same cotangent comparison over the
residue field. Applying the preceding argument to the two
connected fibers there proves the last assertion.
\end{proof}

\begin{corollary}\label{simultaneous}
For any realizable nontrivial target, the minimum source
dimension is attained at test size $m+1$. The same holds for
the minimum largest image dimension. Each statement holds
also within the submersive class whenever nonempty.
\end{corollary}
\begin{proof}
For $m\ge2$ apply Theorem C to a minimizer of the quantity
in question. When $m=1$ the differential is zero and the
wedge of circles on a line attains both minima.
\end{proof}

The role of $m\ge2$ in the fixed-source proof is to leave
the original compatibility relations on edges intact. The
corollary for $m=1$ chooses a source afresh.

\subsection{What happens away from the chosen point?}

\begin{example}[A fiber that no reduction can preserve]\label{jump}
For $m\ge2$, start on the line with a triangulated $m$-sphere,
every vertex recording $x$. At one vertex attach a cone on
a second $m$-sphere by identifying a base vertex with the
chosen vertex. All new vertices record $x$ except the apex,
which records $t=x^2$. Here $k=m+2$ and $e=1$.
For the cone, faces containing the apex are final by adjoining
it. They give the face poset of the second sphere with an
extra least element. The cone algebra is therefore
\[
       (B\odot S^m)\ot_{K[t]\odot S^m}K[t],
                    \qquad B=K[x] .
\]
The left map substitutes $x^2$ and the right collapses the
sphere. Resolving the collapse and using \eqref{diag} on
the primitive sphere class gives $\dd r=2xw$ for
$|w|=m$, $|r|=m+1$. Gluing at the common vertex adds
one closed degree-$m$ generator from the first sphere. Thus the original family has
a model over $B$ of the form
\[
       B\otimes_K\Sym_K(u,w,r),\qquad |u|=|w|=m,\quad
       |r|=m+1,\quad \dd u=\dd w=0,\quad \dd r=2xw .
\]

At $x=1$ all maps are submersive and the pair contracts.
In fact deleting the cone preserves the fibers wherever
$x\ne0$. At zero the pair has zero differential, so the
cotangent fiber has a nonzero class of degree $m+1$.
Proposition~\ref{flags} rules out preserving this fiber
by \emph{any} smooth split realization of test size $m+1$.
\end{example}

\section{Curve images and ramification}\label{curves}

When a parameter pulls back to a square, its linear part
vanishes at the origin but its quadratic part survives.
We compute how such terms compose.

\subsection{A mixed coefficient for the bracket}

For an augmented algebra $C$ put
\[
    \mathcal T_a(C)=[C,K\oplus K[a]]_*
          =\Homk(H_aQ(C),K),\qquad a>0 .
\]
For a positive minimal model the homotopy Lie bracket is
the shifted dual of the quadratic part $\dd_2$ of $\dd$.
The dual of a generator of degree $a$ is placed in degree
$a+1$ for the bracket. We first describe the underlying
bilinear operation by a test that also applies to $\CD$,
where the ordinary algebra may have positive dimension.

Take the graded commutative algebra $P=K[u,v]/(u^2,v^2)$
with $|u|=a$, $|v|=b$, and zero differential. Put $P_0=P/(uv)$.
Adjoin a line $Kh$ to $P$ annihilated by the entire
augmentation ideal, with $|h|=a+b+1$, $\dd h=uv$.
Denote the result by $P^\dagger$. The maps
\[
        P_0\xleftarrow{\ \sim\ } P^\dagger
                               \longrightarrow K\oplus Kh
\]
kill $(uv,h)$ and $(u,v)$, respectively. The left kernel
is contractible. Applying $[C,-]_*$ gives a natural operation
\[
 \beta_{a,b}:\mathcal T_a(C)\times\mathcal T_b(C)
                          \longrightarrow\mathcal T_{a+b+1}(C).
\]
Indeed $P_0$ is the product of the two square-zero tests
over $K$. On a positive minimal model lift a pair $\xi,\zeta$
by sending each generator $r$ to
$\xi(r)u+\zeta(r)v+c(r)h$, where $c(r)$ is the coefficient
of $uv$ in $\dd_2 r$ evaluated on the two linear terms.
This is a chain map since products of length three vanish.
The output is precisely the polarization of $\dd_2$,
including the factor two for a repeated even variable.

To fix signs, write $s$ for suspension here and abbreviate the
operation to $\beta$. Our convention is
\begin{equation}\label{shift}
              [s\xi,s\zeta]=(-1)^a s\beta(\xi,\zeta).
\end{equation}
Indeed $\beta(\zeta,\xi)=(-1)^{ab}\beta(\xi,\zeta)$.
For inputs of degrees $a,b,c$, taking the mixed coefficient
in three variables in $\dd_2^2=0$ gives
\[
       \sum_{\mathrm{cyc}}(-1)^{ac}
                \beta(\beta(\xi,\zeta),\theta)=0 .
\]
Here $\dd_2^2=0$ is the word-length-three part of $\dd^2=0$.
The two identities give graded antisymmetry and Jacobi
after \eqref{shift}. By Proposition~\ref{flags}, restriction
$\mathcal T_a(D)\to\mathcal T_a(\CD)$ is an isomorphism
for $a>0$. Naturality lets us compute on $\CD$.

\subsection{The connecting class}

\begin{proof}[Proof of the bound in Theorem D]
Remove rank-zero faces as in Section~\ref{lower}. Each completed
curve ring embeds in the completed source ring. A uniformizer
pulls back to a nonzero element of positive order by dominance
and injectivity of completion on the local source ring. A
nonzero series in this element is a power times a unit.
Orders of products add since the associated graded ring of
the smooth source is polynomial.

Group faces into connected components $i$ using comparisons
of order one, that is, those with nonzero linear coefficient.
By formal inversion the subrings within each such component
agree. Choose a common parameter $q_i$. A comparison to a
different component $j$ gives
$q_i=f_{ij}(q_j)$ of order at least two, independent of the
particular comparison by the embeddings. Substitution orders
multiply. The order of the parameter in the source strictly
decreases on leaving a component, so a chain cannot return.

Let $U_i$ be the upper set generated by $i$. Then
$U_i\setminus i$ is also an upper set. Put
$L_i=|U_i|$ and $M_i=|U_i\setminus i|$. We have
\begin{equation}\label{relative}
             \mathcal T_a(\CD)=
                  \bigoplus_i H^a(L_i,M_i;K).
\end{equation}
Indeed the dual flag complex uses identity maps within a
component and zero across components. The flags of $L_i$
outside $M_i$ are exactly the flags starting in $i$.

For a general test use Lemma~\ref{charts} on each flag, giving
the value of the parameter of its first face in polynomial
forms. On dropping the first face one substitutes the parameter
from the next face. Other restrictions are ordinary. This
computes the homotopy limit of the mapping spaces. Explicitly,
the nerves of the upper intervals at the faces form a
cofibrant replacement of the constant point on the opposite
poset. They are contractible and the latching maps include
the subcomplexes of strict upper intervals. A natural map
out of this replacement is just the family described above.
For square-zero tests these are relative closed forms. In
the next calculation we use ordinary integration coordinates
on \eqref{relative}. Indeed the contraction
to Whitney forms commutes with restrictions
\cite{Getzler,Lunardon}, and a homotopy of closed forms gives
a coboundary by integration along the interval. Conversely
an exact change $d\lambda$ is realized by adding $d(t\lambda)$
on the prism, with $t$ the interval coordinate.

Represent two classes by relative closed forms $\xi_i,\zeta_i$
of degrees $a,b$. Write the parameter values on flags starting
in $i$ in the order
\[
     \xi_i\otimes u+\zeta_i\otimes v+
                      \gamma_i\otimes uv+\delta_i\otimes h .
\]
For a lift to $P^\dagger$ the restriction of $\gamma_i$
to $M_i$ is prescribed. On a flag there starting in $j$
its value must be
\begin{equation}\label{mixed}
       w_i=\kappa_{ij}\xi_j\zeta_j,\qquad
       \kappa_{ij}=2(-1)^{ab}[q_j^2]f_{ij}.
\end{equation}
This follows by squaring with the forms on the left. No mixed
coefficient from $j$ enters, as the linear term of $f_{ij}$
is zero. The formula defines a closed form on $M_i$.
If dropping the first face changes $j$ to $j'$, the old
expression restricts to zero by relativity. The new one is
zero too, since $f_{ij'}=f_{ij}\circ f_{jj'}$ has order at
least four.

Extend $w_i$ as a form $\gamma_i$ on $L_i$, using the
extension in Lemma~\ref{charts}. With $d$ the form
differential, put $\delta_i=(-1)^{a+b}d\gamma_i$.
It is relative and closed. The total differential of the
parameter value vanishes because $\dd h=uv$. This constructs
the required lift. Projecting to $K\oplus Kh$ shows that
the $i$th component of $\beta_{a,b}$ is
$(-1)^{a+b}\partial_{\mathrm{rel}}[w_i]$, where the connecting
map for $(L_i,M_i)$ takes $[w_i]$ to $[d\gamma_i]$.
In particular it maps to zero in $H^{a+b+1}(L_i;K)$.

Now suppose each $\xi_j$ is zero in absolute cohomology.
Write $\xi_j=d\lambda_j$ on $L_j$. The forms
$\kappa_{ij}\lambda_j\zeta_j$ glue on $M_i$ to a primitive
of $w_i$. Across a change of component the old restriction
vanishes because $\zeta_j$ is relative, while the new
coefficient vanishes by the same order-four calculation.
Thus all connecting classes vanish. This proves that the
kernel of the sum of the absolute maps is central. It contains
every bracket, proving the bound.
\end{proof}

\begin{remark}[Integration and chain signs]\label{integral}
With forms on the left, write a total degree-zero cycle as
$\sum_n\alpha_n$ with $\alpha_n\in\Omega^n\otimes (J_T)_n$.
The equation $d\alpha_{n-1}+(-1)^n\dd_{J_T}\alpha_n=0$
and Stokes' formula give, on an oriented $n$-simplex $\sigma$,
\[
    \dd_{J_T}\int_\sigma\alpha_n
       =(-1)^{n+1}\int_{\partial\sigma}\alpha_{n-1}.
\]
Thus to obtain a chain map with the usual alternating boundary
one uses $\epsilon_n\int_\sigma\alpha_n$ with
$\epsilon_n=(-1)^{n(n-1)/2}$. The net sign in the mixed
operation in integration coordinates is $(-1)^{ab+a+b}$.
This equals $\epsilon_{a+b+1}/(\epsilon_a\epsilon_b)$,
so the sign disappears in the chain coordinates. The
suspension in \eqref{shift} is a separate convention.
\end{remark}

\Needspace{19\baselineskip}
\subsection{Sharpness on the line}

\begin{proof}[Proof of sharpness in Theorem D]
Let $L$ triangulate the two-torus and let $\Delta$ be its cone.
On $X=\A^1$ with $B=K[x]$ record $x$ at each base vertex
and $t=x^2$ at the apex. All nonempty faces except the apex
itself have ring $B$. As in Example~\ref{jump}, the cone gives
\[
        \CD\simeq (B\odot L)\ot_{K[t]\odot L}K[t].
\]
Substitution and collapse give ordinary colimit $B$ with
a section from a base vertex. Write $u,v,w$ for the two circle classes and the
product class of degrees $1,1,2$ in $B\odot L$. Resolving
the collapse by killing the three positive generators and
using \eqref{diag} gives three shifted generators with
\[
       \dd r=2xu,\qquad \dd s=2xv,\qquad
                    \dd z=2xw+2uv .
\]
At the origin the model is minimal with only $\dd z=2uv$
nonzero. This gives a nonzero bracket. To compare with
\eqref{mixed}, put the apex first in the cone orientation
and take the two degree-one classes with cup pairing one.
The relative connecting class then pairs to $-2$ in ordinary
integration coordinates. Remark~\ref{integral} multiplies it
by $\epsilon_3=-1$, giving the coefficient $2$ above.

Here $m=3$, $k=4$
and $\rho_3$ is not surjective. The apex map fails to be
submersive at zero, exactly the hypothesis needed to
exclude this scalar realization in Theorem B.
\end{proof}

\Needspace{15\baselineskip}
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

\setlength{\bibsep}{1.6pt}

\end{document}